\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cS}{\mathcal{S}}

\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathbf{F}}
\newcommand{\pr}[1]{\langle #1\rangle}

\begin{document}

\hypersetup{pdftitle={Lacunary series are transcendental over the field of curve periods},pdfauthor={Shawn Krisman}}
\title[Lacunary series over the field of curve periods]{Lacunary series are transcendental over the field of
curve periods}

\author{Shawn Krisman}


\begin{abstract}
Let $b\ge2$ be an integer and let $(u_n)$ be a sequence of positive integers with
$\liminf u_{n+1}/u_n>1$. Assume the subspace theorem in which the linear forms at the archimedean place have
coefficients in the field $\cF$ generated over $\Qbar$ by iterated integrals on algebraic curves, as recently
announced with a Lean formalisation by OpenAI and not yet refereed. Under this hypothesis we show that
$\xi=\sum_n b^{-u_n}$ is transcendental over $\cF$:
it satisfies no non-zero polynomial equation with curve periods as coefficients. In particular $\xi$ and $\pi$ are
algebraically independent, and $\xi^2+\zeta(3)\xi+\log2\neq0$. The statement $\xi\notin\cF$ follows at once from the
subspace theorem; the point is the polynomial of higher degree, whose root $\xi$ cannot itself serve as a coefficient
because $\cF$ is not known to be algebraically closed. We linearise the polynomial on monomials in the partial sum and in
the next $k$ terms of the series. The degenerate subspaces are described completely by one combined subsequence
extraction, since the subspace theorem returns rational subspaces and the curve periods never enter them. The method
works over any field for which this form of the subspace theorem holds, and under a growth condition that allows
$\liminf u_{n+1}/u_n=1$.
\end{abstract}

\maketitle

% ===========================================================================
\section{Introduction}\label{sec:intro}
% ===========================================================================

Let $\cF\subset\CC$ be the field generated over $\Qbar$ by the iterated integrals
$\int_\gamma\omega_1\cdots\omega_r$ of algebraic one-forms along piecewise $C^1$ paths $\gamma$ with algebraic
end points on smooth affine curves over $\Qbar$. It contains $\pi$ (from $\oint dz/z$ on $\mathbb G_m$),
$\log\alpha$ for $\alpha\in\Qbar^\times$, the periods of elliptic curves over $\Qbar$, and many other numbers studied
in transcendence theory; every element of $\cF$ is a period in the sense of Kontsevich and Zagier~\cite{KZ01}. In
December 2026 OpenAI announced~\cite{OAI382} a family of results on $\cF$, with Lean formalisations. One of them is the
subspace theorem in which the linear forms at the archimedean place have coefficients in $\cF$
(Hypothesis~\ref{hyp:S} below). These results have not been refereed, and we state ours as conditional on that one.

\begin{theorem}\label{thm:main}
Assume Hypothesis~$\cS(\cF)$. Let $b\ge2$ be an integer, let $(u_n)_{n\ge1}$ be a strictly increasing sequence of
positive integers with
\[
\liminf_{n\to\infty}\frac{u_{n+1}}{u_n}>1,
\]
and let $a_n\in\{1,\dots,b-1\}$. Then $\xi=\sum_{n\ge1}a_nb^{-u_n}$ is transcendental over $\cF$.
\end{theorem}

\begin{corollary}\label{cor:indep}
Assume Hypothesis~$\cS(\cF)$, and let $\xi$ be as in Theorem~\ref{thm:main}. For all $x_1,\dots,x_m\in\cF$,
\[
\operatorname{trdeg}_\QQ\QQ(\xi,x_1,\dots,x_m)=1+\operatorname{trdeg}_\QQ\QQ(x_1,\dots,x_m).
\]
In particular $\xi$ and $\pi$ are algebraically independent, $\xi\notin\overline{\QQ(\pi,\log2,\zeta(3))}$,
and $\xi^2+\zeta(3)\xi+\log2\neq0$; for instance $\sum_{n\ge0}2^{-2^n}$ is algebraically independent of $\pi$.
\end{corollary}

For algebraic coefficients the theorem is classical: $\xi$ is transcendental by Ridout's theorem~\cite{Rid57}
(even if only $\limsup u_{n+1}/u_n>1$), and Corvaja and Zannier~\cite{CZ02} extended this, under conditions on
$\alpha$ and on the heights of the $a_n$, to $\sum a_n\alpha^{u_n}$ for algebraic $\alpha$. The same Ridout argument run with Hypothesis~$\cS(\cF)$ gives $\xi\notin\cF$. That argument
uses the linear form $X_1-\xi X_0$, so it needs the number to be excluded as a coefficient. If $P(\xi)=0$ for some
$P\in\cF[X]$ of degree $d\ge2$, then $\xi$ is algebraic over $\cF$, but nothing says $\xi\in\cF$: the field $\cF$ is
not known to be algebraically closed. Likewise, the proof of Corvaja and Zannier puts the algebraic number
$\gamma=\sum a_n\alpha^{u_n}$ into a coordinate $-\gamma+\sum_{n\le N}a_n\alpha^{u_n}$ of the point fed to the subspace
theorem. That point must have coordinates in a number field, so their argument needs $\gamma$ algebraic; moving
$\gamma$ into a linear form instead would need $\gamma$ in the coefficient field.

We instead linearise $P(\xi)=0$. The naive way is to use the vector
$(p_N^jb^{(d-j)u_N})_{0\le j\le d}$, where $\sum_{n\le N}a_nb^{-u_n}=p_N/b^{u_N}$; this works if
$u_{N+1}>\frac{d(d+1)}2u_N$ infinitely often. We keep, as in~\cite{CZ02}, the next $k$ terms
$a_{N+i}b^{-u_{N+i}}$ ($1\le i\le k$) as separate $S$-unit variables, and use all monomials of degree at most $d$ in
the partial sum and these $k$ variables. The cost of the partial sum is then $\binom{d+k+1}{d-1}u_N$, which is
polynomial in $k$, against the gain $u_{N+k+1}\ge\rho^{k+1}u_N$. Many of these monomials coincide or are
proportional (for $u_n=2^n$, $(b^{-u_{N+1}})^2=b^{-u_{N+2}}$), so the points lie in proper subspaces. We do not argue
by induction on the dimension. One combined extraction of a subsequence groups the monomials into classes whose exponents
differ by constants, and the resulting coordinates satisfy no rational linear relation at all
(Lemma~\ref{lem:norel}). Only rational relations need to be excluded, because the subspace theorem returns subspaces
defined over $\QQ$. This is why the method is insensitive to the field of coefficients, and gives a general statement.

\begin{definition}\label{def:G}
For integers $d\ge1$, $k\ge0$ let $T(d,k)=\binom{d+k+1}{k+2}=\binom{d+k+1}{d-1}$. A strictly increasing sequence
$(u_n)$ of positive integers satisfies $(G_d)$ if there are $k\ge0$ and $\eta>0$ with
$u_{N+k+1}\ge(T(d,k)+\eta)\,u_N$ for infinitely many $N$.
\end{definition}

\begin{theorem}\label{thm:general}
Let $K\subseteq\CC$ be a field containing $\Qbar$ for which Hypothesis~$\cS(K)$ holds. Let $b\ge2$, $a_n\in\{1,\dots,b-1\}$,
let $(u_n)$ be strictly increasing, and let $\xi=\sum_na_nb^{-u_n}$.
\begin{enumerate}
\item If $(u_n)$ satisfies $(G_d)$, then $\xi$ is not a root of a non-zero polynomial in $K[X]$ of degree at most
$d$.
\item If $(u_n)$ satisfies $(G_d)$ for every $d$, then $\xi$ is transcendental over $K$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main} is the case $K=\cF$ of Theorem~\ref{thm:general}(2), by Lemma~\ref{lem:growth}. Since $T(d,0)=d(d+1)/2$, the case $k=0$ of
Theorem~\ref{thm:general}(1) is the naive bound; and if $\limsup u_{n+1}/u_n=\infty$ then $(G_d)$ holds with $k=0$
for every $d$. Condition $(G_d)$ for all $d$ is weaker than $\liminf u_{n+1}/u_n>1$: let $u_n=2^n$, except
$u_{m^2}=2^{m^2+1}-m$ for $m\ge1$. Then $2^n\le u_n<2^{n+1}$, so $u_{N+k+1}/u_N>2^{k}$ for all $N$, while
$u_{m^2+1}/u_{m^2}\to1$. For $K=\Qbar$,
Hypothesis~$\cS(\Qbar)$ is the $p$-adic subspace theorem of Schmidt and Schlickewei~\cite{Sch80,Schl77}, and
Theorem~\ref{thm:general} gives nothing beyond Ridout's theorem.

\subsection*{Limits of the method}
The gain comes from the exponential growth of $u_{N+k+1}/u_N$ in $k$. For $u_n=n$ (the rational number $1/(b-1)$)
or for $u_n=n^2$ (theta values such as $\sum b^{-n^2}$) the ratio $u_{N+k+1}/u_N$ tends to $1$ for each fixed
$k$, and the product estimate of \S\ref{sec:proof} fails; see Remark~\ref{rem:control}. For automatic numbers
the analogue of Ridout's argument (Adamczewski, Bugeaud and Luca~\cite{ABL04,AB07}) together with $\cS(\cF)$ gives
$\xi\notin\cF$, but the monomial device has no exponential gain to work with there, and transcendence over $\cF$ remains
open.

% ===========================================================================
\section{The hypothesis}\label{sec:hyp}
% ===========================================================================

Norms: $|\cdot|$ is the usual absolute value on $\CC$; for a prime $p$, $|\cdot|_p$ is the absolute value on
$\CC_p$ with $|p|_p=p^{-1}$; for $x\in\ZZ^n$, $\|x\|=\max_i|x_i|$.

\begin{hypothesis}[$\cS(K)$]\label{hyp:S}
Let $K\subseteq\CC$ be a field. For every finite set $S$ of primes, every $n\ge2$, every invertible matrix
$A\in\mathrm{GL}_n(\CC)$ with entries in $K$, every family of invertible matrices $B_p\in\mathrm{GL}_n(\CC_p)$
($p\in S$) with entries algebraic over $\QQ$, and every $\varepsilon>0$, there are finitely many proper
$\QQ$-subspaces $W_1,\dots,W_t\subsetneq\QQ^n$ such that every non-zero $x\in\ZZ^n$ with
\begin{equation}\label{eq:hyp}
\prod_{i=1}^n|(Ax)_i|\cdot\prod_{p\in S}\prod_{i=1}^n|(B_px)_i|_p\le\|x\|^{-\varepsilon}
\end{equation}
lies in $W_1\cup\dots\cup W_t$.
\end{hypothesis}

Hypothesis~$\cS(\cF)$ is the statement \texttt{integer\_subspace} of the file
\texttt{ComparatorChallenges/CurvePeriodSubspace.lean} in~\cite{OAI382}, where $\cF$ is defined as
\texttt{curvePeriodField}. There the $B_p$ have entries in the algebraic closure of $\QQ_p$ rather than in $\CC_p$;
for matrices with algebraic entries this is the same statement. OpenAI's Lean proof is in the file
\nolinkurl{OAI/NumberTheory/Transcendence/CurvePeriods/ApproximationAndSubspace.lean} of~\cite{OAI382}. We use the
hypothesis only with $B_p$ the identity matrix.

% ===========================================================================
\section{Three elementary lemmas}\label{sec:lemmas}
% ===========================================================================

\begin{lemma}\label{lem:growth}
\begin{enumerate}
\item $T(d,k)\le T(d',k)$ for $d\le d'$; hence $(G_{d'})$ implies $(G_d)$ for $d\le d'$.
\item If $\liminf u_{n+1}/u_n>1$, then $(G_d)$ holds for every $d$.
\item If $(G_1)$ holds, then $\sup_n(u_{n+1}-u_n)=\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is clear. (2) Let $1<\rho<\liminf u_{n+1}/u_n$. Then $u_{N+k+1}\ge\rho^{k+1}u_N$ for all large $N$, while
$T(d,k)=\binom{d+k+1}{d-1}$ is a polynomial in $k$ of degree $d-1$; choose $k$ with $\rho^{k+1}>T(d,k)+1$. (3) If
$u_{n+1}-u_n\le g$ for all $n$, then $u_{N+k+1}/u_N\le1+(k+1)g/u_N\to1$, while $T(1,k)=1$.
\end{proof}

\begin{lemma}\label{lem:count}
Let $\Omega_{d,k}=\{(a,e)\in\ZZ_{\ge0}\times\ZZ_{\ge0}^k:\ a+|e|\le d\}$, where $|e|=e_1+\dots+e_k$. Then
$\sum_{(a,e)\in\Omega_{d,k}}a=T(d,k)$.
\end{lemma}

\begin{proof}
The number of $e\in\ZZ_{\ge0}^k$ with $|e|\le m$ is $\binom{m+k}{k}$. Hence
$\sum_{(a,e)}a=\sum_{j=1}^d\#\{(a,e):a\ge j\}=\sum_{j=1}^d\sum_{a=j}^d\binom{d-a+k}{k}
=\sum_{j=1}^d\binom{d-j+k+1}{k+1}=\binom{d+k+1}{k+2}$, by the hockey-stick identity applied twice.
\end{proof}

\begin{lemma}\label{lem:irr}
Let $a_n\in\{1,\dots,b-1\}$ and let $(u_n)$ be strictly increasing with unbounded gaps $u_{n+1}-u_n$. Then
$\xi=\sum_na_nb^{-u_n}$ is irrational. Moreover, writing $A_N=\sum_{n\le N}a_nb^{-u_n}=p_N/b^{u_N}$ with $p_N\in\ZZ$
and $\tau'_N=\xi-A_N$,
\begin{equation}\label{eq:tail}
0<b^{-u_1}\le A_N\le\xi\le1,\qquad 0<p_N\le b^{u_N},\qquad b^{-u_{N+1}}\le\tau'_N\le b^{1-u_{N+1}}.
\end{equation}
\end{lemma}

\begin{proof}
The bounds \eqref{eq:tail} follow from $1\le a_n\le b-1$ and $\sum_{m\ge u}(b-1)b^{-m}=b^{1-u}$. If $\xi=r/s$, then
$sb^{u_N}\tau'_N=rb^{u_N}-sp_N$ is an integer in $(0,s\,b^{1+u_N-u_{N+1}}]$, which is impossible as soon as
$u_{N+1}-u_N>1+\log_bs$.
\end{proof}

% ===========================================================================
\section{Classes of monomials}\label{sec:classes}
% ===========================================================================

Fix $d\ge1$ and $k\ge0$, and write $\Omega=\Omega_{d,k}$ and $\cE=\{e\in\ZZ_{\ge0}^k:|e|\le d\}$. For
$e\in\ZZ^k$ and $N\ge1$ put
\[
\pr e_N=\sum_{i=1}^ke_iu_{N+i}.
\]
Let $\cN_0$ be an infinite set of positive integers. By finitely many successive extractions (each integer sequence has a
subsequence that is constant or tends to $+\infty$ or to $-\infty$; and $(a_{N+1},\dots,a_{N+k})$ takes finitely
many values) we obtain an infinite $\cN\subseteq\cN_0$ such that
\begin{enumerate}
\item[(i)] $(a_{N+1},\dots,a_{N+k})=\alpha=(\alpha_1,\dots,\alpha_k)$ for all $N\in\cN$;
\item[(ii)] for all $e,e'\in\cE$ the integer $\pr{e-e'}_N$ is constant on $\cN$, or tends to $+\infty$, or tends to
$-\infty$, as $N\to\infty$ in $\cN$.
\end{enumerate}
Both properties pass to infinite subsets of $\cN$. Write $e\sim e'$ if $\pr{e-e'}_N$ is constant on $\cN$. This is an
equivalence relation on $\cE$; call its classes \emph{clusters}. In each cluster $C$ choose $e_C$ with $\pr{e_C}_N$
minimal; since differences within $C$ are constant, the choice does not depend on $N\in\cN$, and
$g_e:=\pr{e-e_C}_N$ is a constant non-negative integer for $e\in C$.

\begin{lemma}\label{lem:clusters}
\begin{enumerate}
\item The cluster of $0$ is $\{0\}$.
\item For distinct clusters $C\ne C'$, $\pr{e_C-e_{C'}}_N\to\pm\infty$ along $\cN$; setting $C<C'$ when
$\pr{e_{C'}-e_C}_N\to+\infty$ defines a total order on the set of clusters.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $0\ne e\in\cE$, $\pr e_N\ge u_{N+1}\to\infty$. (2) By (ii) and the definition of $\sim$; transitivity holds
because the sum of two sequences tending to $+\infty$ tends to $+\infty$.
\end{proof}

Let $J$ be the set of pairs $(C,a)$, with $C$ a cluster and $a\ge0$, such that $a+|e|\le d$ for some $e\in C$.
Choosing such an $e$ for each pair defines an injection $J\to\Omega$ that preserves $a$, so by Lemma~\ref{lem:count}
\begin{equation}\label{eq:sumJ}
\sum_{(C,a)\in J}a\le T(d,k).
\end{equation}
The pairs $j_0=(\{0\},d)$ and $j_1=(\{0\},0)$ lie in $J$, so $|J|\ge2$. For $N\in\cN$ put $D_N=d\,u_{N+k}$ and
\begin{equation}\label{eq:z}
z_{C,a}(N)=p_N^{\,a}\,b^{\,D_N-a\,u_N-\pr{e_C}_N}\qquad((C,a)\in J).
\end{equation}
If $e\in C$ and $a+|e|\le d$ then $a\,u_N+\pr{e_C}_N\le a\,u_N+\pr e_N\le(a+|e|)u_{N+k}\le D_N$, so
$z(N)=(z_j(N))_{j\in J}\in\ZZ^J$, and $z(N)\ne0$.

\begin{lemma}[no rational relation]\label{lem:norel}
Assume that $\xi$ is not a root of a non-zero polynomial in $\QQ[X]$ of degree at most $d$. Let
$\lambda\in\QQ^J\setminus\{0\}$. Then $\sum_{j\in J}\lambda_jz_j(N)\ne0$ for all but finitely many $N\in\cN$.
\end{lemma}

\begin{proof}
Suppose the sum vanishes for $N$ in an infinite set $\cN'\subseteq\cN$. Dividing by $b^{D_N}$ and using
$p_N=b^{u_N}A_N$,
\[
\sum_C b^{-\pr{e_C}_N}Q_C(A_N)=0\qquad(N\in\cN'),
\]
where $Q_C(X)=\sum_{a:(C,a)\in J}\lambda_{C,a}X^a\in\QQ[X]$.
Let $C^*$ be the least cluster (Lemma~\ref{lem:clusters}(2)) with $Q_{C^*}\ne0$; it exists since $\lambda\ne0$. Then
\[
|Q_{C^*}(A_N)|\le\sum_{C>C^*}b^{-\pr{e_C-e_{C^*}}_N}|Q_C(A_N)|\longrightarrow0\qquad(N\to\infty,\ N\in\cN'),
\]
because $0<A_N\le1$. As $A_N\to\xi$, $Q_{C^*}(\xi)=0$, with $Q_{C^*}\in\QQ[X]\setminus\{0\}$ of degree at most $d$:
a contradiction.
\end{proof}

% ===========================================================================
\section{Proof of Theorem~\ref{thm:general}}\label{sec:proof}
% ===========================================================================

\begin{proposition}\label{prop:main}
Assume $\cS(K)$. Let $d\ge1$, assume $(G_d)$, and assume that $\xi$ is not a root of a non-zero polynomial in $\QQ[X]$
of degree at most $d$. Then $\xi$ is not a root of a polynomial in $K[X]$ of degree exactly $d$.
\end{proposition}

\begin{proof}
Let $P(X)=\sum_{j=0}^dc_jX^j\in K[X]$ with $c_d\ne0$ and $P(\xi)=0$. Fix $k,\eta$ as in $(G_d)$, write $T=T(d,k)$,
let $\cN_0$ be the infinite set of $N$ with $u_{N+k+1}\ge(T+\eta)u_N$, and construct $\cN$, the clusters, $J$ and
$z(N)$ as in \S\ref{sec:classes}.

\emph{The linear form.} In $K[X,Y_1,\dots,Y_k]$,
\[
P\Bigl(X+\sum_{i=1}^kY_i\Bigr)=\sum_{(a,e)\in\Omega}c_{a,e}X^aY^e,\qquad
c_{a,e}=c_{a+|e|}\,\frac{(a+|e|)!}{a!\,e_1!\cdots e_k!}.
\]
For $(C,a)\in J$ put $\lambda_{C,a}=\sum_{e\in C,\ a+|e|\le d}c_{a,e}\,\alpha^e\,b^{-g_e}\in K$, and
$L_0(z)=\sum_{j\in J}\lambda_jz_j$. Substituting $X=A_N$, $Y_i=\alpha_ib^{-u_{N+i}}$ and multiplying by $b^{D_N}$, the
monomial $X^aY^e$ with $e\in C$ becomes $p_N^a\alpha^eb^{D_N-au_N-\pr e_N}=\alpha^eb^{-g_e}z_{C,a}(N)$. Hence, with
$\tau_N=\sum_{n>N+k}a_nb^{-u_n}$,
\begin{equation}\label{eq:L0}
L_0(z(N))=b^{D_N}P(A_{N+k})=b^{D_N}\bigl(P(\xi-\tau_N)-P(\xi)\bigr).
\end{equation}
By Lemma~\ref{lem:clusters}(1) the only monomial contributing to $\lambda_{j_0}$ is $X^d$, so $\lambda_{j_0}=c_d\ne0$.

\emph{The forms.} At the archimedean place take $L_0$ and the coordinate forms $z_j$, $j\in J\setminus\{j_0\}$; the
determinant of this system is $\pm c_d\ne0$, and its entries lie in $K$ because $\QQ\subseteq K$. The system does not
depend on $N\in\cN$, because $\alpha$ and the offsets $g_e$ are constant on $\cN$; this is where properties (i)
and (ii) of $\cN$ are used. At each prime $p\mid b$
take the coordinate forms $z_j$, $j\in J$. Write $\Pi(N)$ for the left-hand side of~\eqref{eq:hyp} at $x=z(N)$.
Then
\[
\Pi(N)=\frac{|L_0(z(N))|}{|z_{j_0}(N)|}\prod_{j\in J}\Bigl(|z_j(N)|\prod_{p\mid b}|z_j(N)|_p\Bigr).
\]

\emph{Estimates.} Each $z_{C,a}(N)$ has the form $p_N^ab^t$ with $t\ge0$, and $\prod_{p\mid b}|b|_p=b^{-1}$, so
$|z_{C,a}|\prod_{p\mid b}|z_{C,a}|_p=p_N^a\prod_{p\mid b}|p_N|_p^a\le p_N^a\le b^{au_N}$ by~\eqref{eq:tail}. By
\eqref{eq:sumJ} the product over $J$ is at most $b^{Tu_N}$. Since $\xi-\tau_N=A_{N+k}\in(0,1]$, \eqref{eq:L0} and
\eqref{eq:tail} give $|L_0(z(N))|\le c_1b^{D_N}\tau_N\le bc_1\,b^{D_N-u_{N+k+1}}$ with
$c_1=\max_{0\le x\le1}|P'(x)|$. Finally $z_{j_0}(N)=b^{D_N}A_N^d\ge b^{D_N-du_1}$ and
$0<z_{C,a}(N)=b^{D_N}A_N^ab^{-\pr{e_C}_N}\le b^{D_N}$, so $\|z(N)\|\le b^{D_N}$. Altogether
\[
\Pi(N)\le c_2\,b^{-u_{N+k+1}+Tu_N},\qquad c_2=bc_1b^{du_1}.
\]
For $N\in\cN$ we have $u_{N+k+1}-Tu_N\ge\frac{\eta}{T+\eta}u_{N+k+1}\ge\frac{\eta}{T+\eta}u_{N+k}$. Put
$\varepsilon=\eta/(2d(T+\eta))$. Then $\|z(N)\|^{-\varepsilon}\ge b^{-\varepsilon du_{N+k}}$ and
\[
\Pi(N)\,\|z(N)\|^{\varepsilon}\le c_2\,b^{-\frac{\eta}{2(T+\eta)}u_{N+k}}\longrightarrow0,
\]
so $\Pi(N)\le\|z(N)\|^{-\varepsilon}$ for all large $N\in\cN$.

\emph{Conclusion.} By $\cS(K)$, infinitely many $z(N)$ ($N\in\cN$) lie in one proper $\QQ$-subspace of $\QQ^J$, that is,
satisfy one non-trivial rational linear relation. This contradicts Lemma~\ref{lem:norel}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
By Lemma~\ref{lem:growth}(3) and Lemma~\ref{lem:irr}, $\xi\notin\QQ$. If $\xi\in\Qbar$, then $X-\xi\in K[X]$, and
Proposition~\ref{prop:main} with $d=1$ (its rational hypothesis is $\xi\notin\QQ$) gives a contradiction; so
$\xi\notin\Qbar$. Now let $P\in K[X]\setminus\{0\}$ have degree $d'\le d$ and $P(\xi)=0$; then $d'\ge1$, and
$(G_{d'})$ holds by Lemma~\ref{lem:growth}(1), so Proposition~\ref{prop:main} applies with $d'$ and gives a
contradiction. This proves (1), and (2) follows.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:indep}]
If $\xi$ were algebraic over $\QQ(x_1,\dots,x_m)\subseteq\cF$ it would be algebraic over $\cF$. The remaining
statements follow once $\pi,\log2,\zeta(3)\in\cF$. For $\pi$ and $\log2$ use $dz/z$ on
$\mathbb G_m=\operatorname{Spec}\Qbar[z,z^{-1}]$, along the loop $s\mapsto e^{2\pi is}$ and along $s\mapsto1+s$.
The definition of $\cF$ allows no tangential base points, so $\zeta(3)=\mathrm{Li}_3(1)$ needs a short argument. Let
$A=\Qbar[t,t^{-1},(1-t)^{-1}]$, $\omega_0=dt/t$, $\omega_1=dt/(1-t)$, and let $\gamma$ be a path in the punctured disc
$0<|t|<1$ from $\tfrac12$ to $c\in\{\tfrac14,-\tfrac12\}$ (a segment, or the upper half of the circle $|t|=\tfrac12$).
On the disc $\mathrm{Li}_n(t)=\sum_mt^m/m^n$ satisfies $d\,\mathrm{Li}_1=\omega_1$ and
$d\,\mathrm{Li}_n=\mathrm{Li}_{n-1}\,\omega_0$, so integrating along $\gamma$ three times gives
\[
\mathrm{Li}_3(c)-\mathrm{Li}_3(\tfrac12)=\mathrm{Li}_2(\tfrac12)\int_\gamma\omega_0+\mathrm{Li}_1(\tfrac12)\int_\gamma\omega_0\omega_0
+\int_\gamma\omega_1\omega_0\omega_0,
\]
with iterated integrals $\int_\gamma\eta_1\cdots\eta_r=\int_{0<s_1<\dots<s_r<1}\eta_1(s_1)\cdots\eta_r(s_r)$. These
iterated integrals lie in $\cF$, and so do $\mathrm{Li}_1(\tfrac12)=\log2$ and
$\mathrm{Li}_2(\tfrac12)=\tfrac{\pi^2}{12}-\tfrac12\log^22$. Hence $D_1=\mathrm{Li}_3(\tfrac14)-\mathrm{Li}_3(\tfrac12)$ and
$D_2=\mathrm{Li}_3(-\tfrac12)-\mathrm{Li}_3(\tfrac12)$ lie in $\cF$. The distribution relation
$\mathrm{Li}_3(\tfrac14)=4(\mathrm{Li}_3(\tfrac12)+\mathrm{Li}_3(-\tfrac12))$ gives $7\,\mathrm{Li}_3(\tfrac12)=D_1-4D_2\in\cF$,
and Landen's formula $\mathrm{Li}_3(\tfrac12)=\tfrac78\zeta(3)-\tfrac{\pi^2}{12}\log2+\tfrac16\log^32$ gives
$\zeta(3)\in\cF$.
\end{proof}

% ===========================================================================
\section{Remarks}\label{sec:remarks}
% ===========================================================================

\begin{remark}[controls]\label{rem:control}
For $u_n=n$ and $b=2$, $\xi=1$ is rational. Here $u_{N+k+1}/u_N\to1\le T(d,k)$ for every $k$, so no $\eta>0$
works and $(G_d)$ fails. The inequality $\Pi(N)\le\|z(N)\|^{-\varepsilon}$ is then false, not merely unproved: for
$P(X)=(X-1)(X-\pi)$, $d=2$, $k=3$ and $20\le N\le55$ one finds $-\log_b\Pi(N)/\log_b\|z(N)\|\approx-1.3$. The hypothesis of Lemma~\ref{lem:norel} fails too ($\xi\in\QQ$), and
true rational relations exist: the vectors $z(N)$ span a space of dimension $3<|J|=6$. Conversely, for $u_n=2^n$, $d=2$, $k=2$ and the polynomial
$P(X)=(X-\xi)(X-\pi)$, which has the root $\xi$ but is not known to have coefficients in $\cF$, the product
inequality holds with $\varepsilon\approx0.38$ and the vectors $z(N)$ have full rank $|J|=9$. The argument stops
only at the requirement that the coefficients of $L_0$ lie in $K$. (These are numerical checks, computed with exact
integers for $z(N)$ and $3000$ digits for $L_0$.)
\end{remark}

\begin{remark}[other bases and digits]
The proof uses $a_n\in\{1,\dots,b-1\}$ only through~\eqref{eq:tail} and Lemma~\ref{lem:irr}; any bounded non-zero
integer digits work once $\xi\notin\Qbar$ is known by other means. (For signed digits, the lower bound for $|z_{j_0}(N)|$ holds for large $N$ because $\xi\ne0$.) For a rational base
$b=r/s$ with $r>s\ge1$ one would take $S$ to be the primes dividing $rs$. The partial sums then cost about
$T\,u_N\log r$ against a gain of $u_{N+k+1}\log(r/s)$, so one needs $\rho^{k+1}>T(d,k)\log r/\log(r/s)$, which again
holds for large $k$; we have not checked the remaining details (the analogues of~\eqref{eq:tail} and
Lemma~\ref{lem:irr}).
\end{remark}

\begin{remark}[values at algebraic points]
Corvaja and Zannier~\cite{CZ02} prove the transcendence of $\sum_na_n\alpha^{u_n}$ for algebraic $\alpha$ with
$|\alpha|<1$. Extending Theorem~\ref{thm:main} to such $\alpha$ needs the number-field form of the hypothesis (also
stated in~\cite{OAI382}) and control of the places at which $|\alpha|_v\ge1$; we have not pursued this.
\end{remark}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used
to search the literature, to develop and referee the proofs, to run the numerical checks and to draft this text. The
author directed the project and is responsible for its content. The hypothesis on which the results depend comes
from an unrefereed release by OpenAI~\cite{OAI382}.

\end{document}